\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Yan Ru Pei},pdfsubject={Working paper, v1, December 18, 2026}}
\newcommand{\norm}[1]{\lVert #1\rVert_{\mathrm F}}
\newcommand{\op}[1]{\lVert #1\rVert_{\mathrm{op}}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\openpre}[2]{\href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/preprints/#1/paper.pdf}{#2}}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 18, 2026\\[3pt]\small Working paper, v1}
\newcommand{\disclosure}{%
  \paragraph*{Author's note.}
  OpenAI Codex developed the arguments and drafted the manuscript at the author's direction.
  Separate Codex reviewers checked the local proofs. This working paper has not undergone
  human peer review. The cited preprint theorems are used as stated, without an
  independent audit of their proofs.}

\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\hypersetup{pdftitle={Modular tensor crossings and the Ising checkerboard},
  pdfkeywords={arithmetic tensor geometry, modular approximation, Ising model, reflected entropy}}
\title{\bfseries Modular tensor crossings and the Ising checkerboard}

\begin{document}
\maketitle

\begin{abstract}
We study the approximation of $P_{ik}Q_{jl}$, for two joint probability tables $P,Q$, by the sum of two tensors of bounded flattening ranks across $ij\mid kl$ and $il\mid jk$. The sum lies on a dyadic grid and may be corrected entrywise by multiples of a fixed power of two. Assuming the geometric and arithmetic crossing bounds of OpenAI and Feng, we give upper and lower bounds on the relative Frobenius error in terms of the normalized squared singular values of $P$ and $Q$. These bounds require no concentration hypothesis. For two independent samples from the zero-field Ising model on a free square, with the two sublattices as indices, we obtain the common width exponent $\sqrt{2}\,h(K)$ at every finite ferromagnetic coupling $K$ under the stated precision hypotheses. Here $h(K)$ is the entropy per black site of the reduced square-root Gibbs state at coupling $2K$.
\end{abstract}

\section{Introduction}

Let $(i,k)$ and $(j,l)$ be independent pairs with joint distributions $P$ and $Q$, respectively. We consider approximations of the form
\[
 P_{ik}Q_{jl}\ \simeq\
 \sum_{a=1}^{m} A_{aij}B_{akl}+
 \sum_{c=1}^{v} C_{cil}D_{cjk}+G_{ijkl}.
\]
The sum of the two factorizations is constrained to $2^{-b}\mathbb Z$ entrywise, and the correction $G$ takes values in $2^q\mathbb Z$. The widths $m$ and $v$ bound the ranks in two different matrix flattenings (Figure~\ref{fig:cuts}). Our question is how the best relative Frobenius error depends on these widths.

For ordinary approximation the singular vector bases of $P$ and $Q$ reduce the problem to weighted diagonal tensors \cite{prior}. In the modular problem a change of basis need not preserve either lattice. We use integer approximations to the maps on singular subspaces and a restriction to matchings for the part of the spectrum where the rounding error is too large.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line width=.6pt,font=\small]
\foreach \offset in {0,4.2,8.4}{
\begin{scope}[xshift=\offset cm]
\coordinate(i)at(-1,.56);\coordinate(j)at(1,.56);
\coordinate(k)at(1,-.56);\coordinate(l)at(-1,-.56);
\ifdim\offset pt=0pt
  \draw(i)--(k);\draw[preaction={draw=white,line width=3pt}](j)--(l);
\else\ifdim\offset pt<6pt
  \draw(i)--(0,.45)--(j) (l)--(0,-.45)--(k);
  \draw(0,.45)--node[right]{$m$}(0,-.45);
  \fill(0,.45) circle(1.9pt) (0,-.45) circle(1.9pt);
\else
  \draw(i)--(-.76,0)--(l) (j)--(.76,0)--(k);
  \draw(-.76,0)--node[above]{$v$}(.76,0);
  \fill(-.76,0) circle(1.9pt) (.76,0) circle(1.9pt);
\fi\fi
\foreach \id/\where in {i/above,j/above,k/below,l/below}{
\fill(\id)circle(1.5pt)node[\where=1pt]{$\id$};}
\end{scope}}
\node at (2.1,0){$\simeq$};
\node at (6.3,0){$+$};
\end{tikzpicture}
\caption{The pairing $ik\mid jl$ and the two factorizations of widths $m$ and $v$. The crossing at left has no summation index. The modular correction is omitted.}
\label{fig:cuts}
\end{figure}

Section~\ref{sec:flat} treats identity matrices of unequal sizes. Section~\ref{sec:profile} gives the error bounds for general probability tables. In particular, for $m=v=\lfloor 2^{nr}\rfloor$, the squared error is controlled, up to arbitrarily small fixed margins, by
\[
 \Pr\!\left\{\sqrt{U^2+V^2}>r\right\},
\]
where $U,V$ are the independent normalized self-information variables associated with the two singular spectra (Section~\ref{sec:profile}). In Section~\ref{sec:ising} we prove their concentration for the Ising checkerboard, including at criticality. The resulting exponent concerns representation of the joint table and does not give a bound on the time required to sample from it.

\section{Two flat wires with different alphabet sizes}\label{sec:flat}

We first isolate the arithmetic input and derive the version we need for two possibly different alphabets. Throughout, logarithms are binary and widths are positive integers. Use $i,k\in[d]$, $j,l\in[e]$. Write
\[
  Y^0_{ijkl}=\mathbf 1_{i=k}\mathbf 1_{j=l},\qquad
  X_{ijkl}=A_{aij}B_{akl}+C_{cil}D_{cjk},\qquad T=X+G .
\]
Only $a,c$ are summed. They take $m,v$ values, respectively. The four factors are arbitrary real arrays. The \emph{sum} $X$ is entrywise in $2^{-b}\mathbb Z$ and $G$ is entrywise in $2^q\mathbb Z$ for integers $b\ge0$, $q\ge1$. Write $\norm{\cdot}$ for Frobenius norm.

Let $\log d=nx+o(n)$, $\log e=ny+o(n)$, $\log m\le n\rho+o(n)$, $\log v\le n\tau+o(n)$. All four rates are nonnegative. Put
\begin{equation}\label{eq:margin}
  M(x,y)=\min\left\{x+y-\max(\rho,\tau),\
            \sqrt{x^2+y^2}-\sqrt{(\rho^2+\tau^2)/2}\right\}.
\end{equation}
The two terms have different origins. A single pairing can enumerate all $de$ matches. If neither pairing can afford that, the two widths face a joint Euclidean constraint.

\begin{proposition}[Flat rectangle]\label{prop:flat}
If $M(x,y)>0$ and $\log(1+b/q)=o(n)$, the infimum of $\norm{Y^0-T}/\norm{Y^0}$ tends to one. If $M(x,y)\le0$, there are exact integer scores, $G=0$, with log widths at most $n\rho+o(n),n\tau+o(n)$. The latter assertion permits sublinear slack in log width.
\end{proposition}

\paragraph{Inputs.}
We use the planar pricing rules and the integral shifted crossing construction of \cite[Eq.~(2.3), Theorems 4.1 and 5.3, \S4.2]{geo}. For modular errors we use Feng's amplification inequality \cite[Lemma 14.3b]{feng}, which invokes the modular comparison of \cite[Theorems 5.8 and 8.1]{atg}. In particular the small-entropy estimate below is Feng's Corollary 14.4 argument. We give the angle choice for unequal alphabet sizes explicitly.

\begin{proof}
Place $i,j,k,l$ at $u,w,-u,-w$, where $u,w$ are unit vectors with inner product $c\in(-1,1)$. We want
\[
 \rho^2 < x^2+y^2+2xyc,\qquad
 \tau^2 < x^2+y^2-2xyc .
\]
For $xy>0$ the open interval for $c$ is nonempty by the quadratic constraint and intersects $(-1,1)$ by the single-pairing constraint. If $xy=0$, take $c=0$. The target price is $W=2(\log d+\log e)$, exactly the cost of gathering the four legs at the origin. Write $\Delta=\|u+w\|_2+\|u-w\|_2$ for the half-perimeter and $\mathcal P$ for the supremum of ordinary compatible planar prices over $\mathbb C$.

For the first summand, put its two internal vertices at $\pm t z$, with $z=(xu+yw)/\|xu+yw\|_2$. Supply the external indices to these vertices and connect the internal label. For fixed small $t>0$, the price is bounded by
\[
  2\log d\,\|u-tz\|_2+2\log e\,\|w-tz\|_2+2t\log m
  \ \le\ W-2nt(\|xu+yw\|_2-\rho)+nt^2(x+y)+o(n).
\]
This uses $\|u-tz\|_2\le 1-t\langle u,z\rangle+t^2/2$. In the second summand replace $w$ by $-w$, change $z$ accordingly and use $\tau$. Both prices are at most $W-\Omega(n)$. The price for the sum is at most the larger price plus $\Delta$, including when one summand vanishes. If $X=0$, each target one already costs at least one in absolute error. Otherwise $\Lambda=W-\mathcal P(X)\ge c_0n$ for some $c_0>0$ eventually.

Suppose the relative error $\epsilon$ is bounded away from one on the low side along a subsequence. For $k_0=n^2$, set $t_0=q/(k_0 b+q)$, $\alpha=\log(1+3\epsilon^{k_0})$, $s=\alpha/t_0$. Then $s=o(1)$. The alphabet sizes in the zero-excess amplification inequality may differ. For clarity, that inequality uses $V=Y^0-G$ and $L=V-X$. In $V^{\otimes k_0}-L^{\otimes k_0}$ a telescoping sum leaves one copy of $X$ in each term. Gathering the others at the origin loses no excess price. The error becomes $\epsilon^{k_0}$, fractional precision grows to $k_0 b$ and the modulus is preserved. By \cite[Eq.~(14.7)]{feng} and the chain rule for entropy,
\[
 (1-s)(\Lambda/\Delta-\log k_0)
 \le h_2(t_0)/t_0+h_2(s)
 \le \log(\mathrm e/t_0)+1=o(n),
\]
a contradiction. Here $h_2$ is binary entropy. The zero score gives relative error one.

For the construction, if $\max(\rho,\tau)\ge x+y$, enumerate all matched pairs in the larger bank. Otherwise $x,y>0$ and $S=x^2+y^2$ satisfies $2S\le\rho^2+\tau^2$. Both rates are positive. Choose $\xi\in(-S,S)$ with $S-\tau^2\le\xi\le\rho^2-S$. The shifted crossing theorem constructs integral factorizations at log rates $\sqrt{S+\xi},\sqrt{S-\xi}$ for alphabets with log rates $x,y$. To cover the actual alphabet sizes, take the first construction size $N$ with both large enough. For each fixed $\eta>0$, eventually no $N<(1-\eta)n$ suffices and $N=\lceil(1+\eta)n\rceil$ suffices. Hence $N/n\to1$. Restrict matched labels on both sides. This preserves integrality and cannot increase either width.
\end{proof}

\section{The whole error profile}\label{sec:profile}

Let $P,Q$ be two joint probability tables. Their sizes can vary with $n$, with each dimension at most $2^{Cn}$ for a fixed $C>0$. They need not be copies, and neither need be a product across sites. In the same four-leg model take
\[
 Y_{ijkl}=P_{ik}Q_{jl},\qquad
 E_n=\inf_{X,G}\frac{\norm{Y-X-G}}{\norm Y}.
\]
Use $m=\lfloor 2^{n\rho}\rfloor$, $v=\lfloor 2^{n\tau}\rfloor$ and the two integer bit counts from Section~\ref{sec:flat}. Write $s_i$ for the positive singular values of $P$ and $p_i=s_i^2/\norm P^2$. Draw $I$ with probabilities $p_i$ and put $U=-n^{-1}\log p_I$. Define $V$ by an independent draw for $Q$. The random variables are in bits per unit of $n$.

\begin{theorem}[Modular profile]\label{thm:profile}
For every fixed $\delta>0$ the following bounds hold, with $M$ as in \eqref{eq:margin}.
\begin{align}
 E_n^2 &\ \ge\ \Pr\{M(U,V)>\delta\}-o(1)
 &&\text{if }\log(1+b/q)=o(n),\label{eq:lower}\\
 E_n^2 &\ \le\ \Pr\{M(U,V)>-\delta\}+o(1)
 &&\text{if } b\ge4\lceil(4C+3)n\rceil .\label{eq:upper}
\end{align}
The lower bound also allows $o(n)$ increases in log widths. No value at a jump of the limiting profile is specified.
\end{theorem}

For equal rates $r$, $M(U,V)=\sqrt{U^2+V^2}-r$. For example, if the two surprises converge in probability to $h_P,h_Q$, the minimum common width at fixed tolerance in $(0,1)$ has log rate $\sqrt{h_P^2+h_Q^2}$ whenever both precision conditions hold. This remains true for modulus two. The same radius for ordinary approximation is discussed in \cite{prior}. The new difficulty is that an orthogonal change of basis rarely sends multiples of two to multiples of two.

\paragraph{Proof of the upper bound.}
Partition both singular lists by their surprises in bins of small fixed length $\eta$ on $[0,C+1]$. The omitted probability is at most $2^{-n}$ per list by the dimension bound. For a pair of bins meeting $M\le-\delta$, take their upper endpoints $x,y$. Their label counts are at most $2^{nx},2^{ny}$. Choose $\eta$ sufficiently small that $M(x,y)<-\delta/2$. With strict slack, reduce both positive width rates by a sufficiently small fixed amount, keeping zero rates at zero. If a rate is zero the strict inequality forces the other rate to exceed $x+y$ and enumeration in that bank suffices. Otherwise use Proposition~\ref{prop:flat} on the upper endpoint dimensions rounded up. Restrict to the bins, and extend by zeros outside them. There are constantly many bins, so concatenating factors fits both budgets. An unused bank can always be set to zero.

The sum before rotating back is the integer crossing on retained blocks. Its norm is at most $2^{Cn}$. Apply four local maps, the singular vector matrices with singular values absorbed on one end of each wire. Their operator norms are at most one. Round each map to $B=\lceil(4C+3)n\rceil$ fractional bits. Its operator error is at most $2^{Cn-B}$ by Frobenius norm. Telescoping over the four legs costs $O(2^{2Cn-B})=o(\norm Y)$, since $\norm Y\ge 2^{-2Cn}$. Applied to the integer \emph{sum}, these maps produce a $4B$-bit score regardless of individual factor heights. The discarded squared mass proves \eqref{eq:upper}.

\subsection{Two ways of finding a flat obstruction}

For the converse fix a decoded table $T=X+G$ with $\norm T\le 2\norm Y$. Tables outside this ball have relative error greater than one. We shall show that the inner product of $T$ with any collection of hard singular blocks is negligible. This formulation lets us measure different parts of the same residual in different bases without charging it twice.

\paragraph{Small flat targets.}
Suppose restrictions and integer maps on individual legs give a decoded array $T'$ and a target $aY^0$, with $a>0$ tending to zero. Suppose their sizes have limiting rates $x,y$ with $M(x,y)>0$ and
\[
 \norm{aY^0-\lambda T'}\le(1-c)\norm{aY^0}
\]
for fixed $c>0$ and fixed real $\lambda$. Multiply $T'$ by the nearest integer to $\lambda/a$. For fixed $\lambda\ne0$, the relative rounding error is $O(a/|\lambda|)$ because $\norm{\lambda T'}\le2a\norm{Y^0}$. This would approximate $Y^0$ strictly better than zero, contrary to Proposition~\ref{prop:flat}. All integer maps act on $X$ and $G$ separately and preserve both grids and widths. We estimate their action only on $T$, so even very large cancellation is harmless.

\paragraph{A polynomial list of singular blocks.}
For each wire put $a_P=-n^{-1}\log\norm P^2$, so $0\le a_P\le 2C$. Since $\sum s_i\le\sum_{ik}P_{ik}=1$ by the triangle inequality for nuclear norm,
\begin{equation}\label{eq:tail}
 \Pr(U>a_P+g)\le 2^{-ng/2}.
\end{equation}
Indeed each contributing $s_i$ is at most $2^{-n(a_P+g/2)}$. Use the same convention for $Q$. Choose a common $g$ between $n^{-1/3}$ and $n^{-1/6}$ such that both bands
\[
   a_P-8g\le U<a_P-g,\qquad
   a_Q-8g\le V<a_Q-g
\]
have probability $o(1)$. There are order $\log n$ disjoint choices at successive ratios of nine. The sum of the two probabilities over these choices is at most two.

Discard those two bands and the upper tails in \eqref{eq:tail}. Call labels with $|U-a_P|\le g$ the end group. The other retained group has $U<a_P-8g$. Similarly for $Q$. Subdivide each group by bins of length $n^{-2}$ in normalized surprise. Discard bins of mass below $n^{-4}$, at total cost $o(1)$. There are $O(n^2)$ bins per list. A bin containing surprise $u$ has size $2^{nu+O(\log n)}$ and its singular values agree up to a factor $1+O(1/n)$.

In singular coordinates, keep as hard targets all bin pairs meeting $M>\delta$. Include the \emph{whole} end-by-end block if any retained pair in it meets this condition. We may include discarded small bins in this last block. The margin changes by $O(g)$ there. All selected blocks are mutually orthogonal when rotated back to the original coordinates. Their sum $Y_H$ has squared norm at least $(\Pr\{M>\delta\}-o(1))\norm Y^2$.

\paragraph{Blocks with at least one label group below the end.}
Suppose the absolute inner product of $T$ with the sum of these hard blocks is at least $\eta\norm Y^2$ along a subsequence for fixed $\eta>0$. Choose the sign and $\lambda=\pm\eta/4$. Summing over the corresponding disjoint output blocks in singular coordinates, the squared error of $\lambda T$ improves on the zero score by at least $\eta^2\norm Y^2/4$. Here each block uses all four indices of its two bins, and the sum of the squared norms of the projected tables is at most $4\norm Y^2$. Thus some block has a fixed fractional improvement. Its target norm is at least $n^{-4}\norm Y$.

Let $L_1,\ldots,L_4$ be the four singular projections onto that block, with orthonormal rows numbering $r_j$ for leg $j$. For each $j$ set $D_j=\lceil n^8\sqrt{r_j}\rceil$. Round every entry of $D_jL_j$ independently to a neighboring integer with the original mean. Denote the rounded matrix divided by $D_j$ by $B_j$. Then
\[
 \mathbb E B_j=L_j,\qquad
 \mathbb E(B_j^\top B_j)\preceq L_j^\top L_j+\tfrac14 n^{-16} I .
\]
By independence and subtraction of the squared mean,
\[
 \mathbb E\norm{(\bigotimes_j B_j-\bigotimes_j L_j)T}^2
 \le\big[(1+n^{-16}/4)^4-1\big]\norm T^2 .
\]
Every nonconstant term in the expanded upper bound has at least one small scalar factor, and all projection norms are at most one. Choose an outcome with $o(1)$ relative perturbation on this block.

Apply the integer maps $D_jB_j$ and replace the projected target's nonzero entries by a common value at relative cost $O(1/n)$. The common value has logarithm
\[
 \tfrac n2\big[(u-a_P)+(v'-a_Q)\big]+O(\log n),
\]
where $u,v'$ are the two surprises in the bins. Indeed each pair of maps contributes the log bin size up to $O(\log n)$. One difference is at most $-8g$ and the other at most $g$. The value tends to zero. Pass to convergent bin rates by compactness. Their limiting margin is positive. The small-flat-target argument gives a contradiction.

\subsection{The endpoint without concentration}

It remains to bound the inner product with the end-by-end block. Here integer rounding might amplify the target too much. Instead, we recover the small-singular-value part by cutting out a sparse set of \emph{original entries}. This step uses the probability normalization.

\begin{lemma}[Recovering an end group]\label{lem:recover}
Let $H$ be the part of $P$ on $|U-a_P|\le g$, expressed in the original coordinates. There is a table $Z$ obtained by zeroing entries of $P$ with $\norm{H-Z}=o(\norm P)$. Its positive entries lie between $2^{-n(a_P+g)}$ and $2^{-n(a_P-2g)}$. Each row and column contains at most $2^{3ng}$ of them.
\end{lemma}
\begin{proof}
Write $P=L+H+E$ where $L$ has $U<a_P-8g$. Then $\norm E=o(\norm P)$,
$\operatorname{rank} L\le2^{n(a_P-8g)}$, and $\op H\le2^{-n(a_P-g/2)}$. Here $\op{\cdot}$ denotes operator norm.

Delete rows and columns of total probability above $t=2^{-n(a_P-2g)}$, marking the retained submatrix with a bar and padding by zeros. At most $1/t$ rows and as many columns are lost. Hence $\norm{H-\bar H}\le 2t^{-1/2}\op H=o(\norm P)$. Positivity gives $\op{\bar P}\le t$ by the row and column sum bound. Project $\bar P-\bar H-\bar E$ onto the column space of $\bar L$. Thus
\[
 \norm{\bar L}\le 2^{n(a_P-8g)/2}\big(t+\op H\big)+\norm E=o(\norm P).
\]
Consequently $\bar P$ approximates $H$. Removing entries below $2^{-n(a_P+g)}$ costs at most that threshold in squared norm by unit total mass. The retained row and column sums give the claimed degree bound.
\end{proof}

Apply the lemma to both tables. If the end-by-end target had inner product of magnitude at least $\eta\norm Y^2$ with $T$, the replacement $Z_P\otimes Z_Q$ in the crossing order would still have inner product of magnitude at least $\eta\norm Y^2/2$ for large $n$. Pass to limits $a_P\to x$, $a_Q\to y$ with $M(x,y)>0$. In particular $x+y>0$.

Group positive entries of each sparse table by magnitude to ratio $1+1/n$. In each bin color the bipartite edges greedily into at most twice the maximum degree many matchings. This gives $2^{o(n)}$ matchings per table. Discard those whose squared weight is less than $1/(nN_P)$ times $\norm P^2$, where $N_P$ is the number of matchings, and similarly for $Q$. The discarded mass vanishes. Every remaining matching has size $2^{nx+o(n)}$ or $2^{ny+o(n)}$, respectively, by the entry bounds and minimum mass.

Pairs of matchings partition the retained \emph{matched coordinates}. Use a fixed small signed $\lambda$ as before. Since the total squared norm of $T$ there is at most $4\norm Y^2$, some pair has fixed relative improvement on its matched coordinates. Let the squared target mass there be $W\ge 2^{-o(n)}\norm Y^2$ and the two sizes $N_1,N_2$. Flatten the entries of the target on these coordinates to one common $a=2^{-n(x+y)+o(n)}$ at negligible relative cost.

Each matching identifies its row and column labels bijectively. Independently choose uniform subsets of sizes
\[
 D_j=\max\{1,\lfloor N_j W/(n\norm Y^2)\rfloor\},\qquad j=1,2,
\]
using the same subset on the two ends of a match. The log rates are unchanged, including when one rate is zero. Every matched coordinate survives with probability $p=D_1D_2/(N_1N_2)$. An unmatched coordinate in the full rectangle requires two different labels on at least one side. It cannot survive if that side retains only one label. Otherwise its probability is at most $pW/(n\norm Y^2)$ by sampling without replacement. Thus the expected off-target squared norm of $\lambda T$ on the restricted rectangle is $O(pW/n)$. The on-target squared error shrinks in expectation by the factor $p$, exactly the deterministic reduction in flat squared target norm. Some restriction retains a fixed relative improvement on the entire flat rectangle. Since $a\to0$, this contradicts the flat proposition once again.

We have proved $|\langle T,Y_H\rangle|=o(\norm Y^2)$, by contradiction along arbitrary subsequences. Since $Y-Y_H$ is orthogonal to $Y_H$,
\[
 \norm{Y-T}^2=\norm{Y-Y_H-T}^2+\norm{Y_H}^2-2\langle T,Y_H\rangle .
\]
This proves \eqref{eq:lower} and completes the proof of Theorem~\ref{thm:profile}.

\section{An interacting Ising checkerboard}\label{sec:ising}

Consider a free even $L\times L$ square with $n=L^2/2$ spins of each color. Give a configuration probability proportional to $\exp(K\sum_{x\sim y}\sigma_x\sigma_y)$, where each nearest-neighbor edge is counted once, $K$ is finite and nonnegative and there is no field. Read the black spins into string $i$ and the white spins into string $k$. Let $P_{ik}$ be their joint probability. Take $Q=P$ for the second, independent sample.

\begin{theorem}\label{thm:ising}
The surprise $U$ converges in probability to a number $h(K)$, the entropy per black site of the black marginal of the square-root Gibbs state at $2K$. We have $0<h(K)<1$ for $0<K<\infty$ and $h(K)\to0$ at both ends. At $K=0$ the entropy vanishes. Under Theorem~\ref{thm:profile}, with both precision conditions, the least common width $R$ at any fixed relative tolerance in $(0,1)$ satisfies
\[
 \lim_{L\to\infty}\frac{\log R}{n}=\sqrt2\,h(K).
\]
\end{theorem}

The entropy assertion uses only the two-dimensional Gibbs-state classification and elementary arguments. Square-root classical states and sublattice entanglement have been studied in \cite{peps,sl}. In the terminology of \cite{df}, the entropy here is the reflected entropy per black site of the \emph{squared and renormalized} joint law. Indeed its canonical purification has coefficients $P_{ik}/\norm P$ on $|i,i\rangle|k,k\rangle$. The general quantum Shannon--McMillan theorem \cite{bks} concerns restrictions of an ergodic state. Here we work directly with finite free boundaries and prove concentration by conditioning on sparse separators.

\subsection{Local representation of the reduced state}

If $\pi_{2K}$ is the classical Gibbs distribution at coupling $2K$, the entries of $P/\|P\|_F$ are exactly $\sqrt{\pi_{2K}(i,k)}$. Thus the probabilities in the singular-value test of Theorem~\ref{thm:profile} are the eigenvalues of the trace-one positive matrix $\rho=PP^\top/\|P\|_F^2$. Conditional on the whites $w$ at $2K$, the black sites are independent. At a black site $x$ write $\phi_x(w)$ for the unit two-vector with entries
$\sqrt{\exp(2K s H_x)/(2\cosh(2K H_x))}$ for $s=\pm1$, where $H_x$ is the sum of its neighboring white spins. Then
\[
\rho=\mathbb E_{w\sim\pi_{2K}}\ \bigotimes_{x\ \mathrm{black}}
|\phi_x(w)\rangle\langle\phi_x(w)|.
\]
Tracing out any sites simply deletes their factors. Thus a marginal on any set of black sites needs only the white-neighbor distribution.

Write $S(\rho)=-\sum_i\lambda_i\log_2\lambda_i$ for spectral entropy with $0\log 0=0$. We use additivity on products, subadditivity on disjoint sets, and
$\sum_z p_z S(\rho_z)\le S(\sum_z p_z\rho_z)\le \sum_z p_z S(\rho_z)+H(p)$.
For clarity, entropy in any diagonal basis dominates spectral entropy since the squared basis-change entries are doubly stochastic. Measuring in a product of marginal eigenbases and applying classical subadditivity proves subadditivity. Measuring in the mixture eigenbasis and using classical concavity proves the lower mixture bound. For the upper bound take columns $\sqrt{p_z\lambda_{z,i}}\,v_{z,i}$ from the component eigenpairs. Their Gram matrix has the same nonzero spectrum as the mixture and diagonal $p_z\lambda_{z,i}$. Entropy of that diagonal gives the upper bound. Continuity in fixed dimension follows from continuity of ordered eigenvalues.

\subsection{Boundary independence of the entropy density}

Define $\rho_B^+$ on the black sites of a finite square $B$ by that formula applied to the infinite plus Gibbs measure at $2K$. This defines consistent marginals. Along even squares the limit of $S(\rho_B^+)/|B_{\rm black}|$ exists. Partition into even squares of fixed side $t$ and a remainder of vanishing density. Translation invariance and subadditivity bound the limsup by every fixed-square density, hence by their infimum. Call the limit $h(K)$.

Partition a large square into tiles of black sites according to the underlying square grid. Mark every white vertex adjacent to black sites in two or more tiles. Condition on the marked white spins $z$. All remaining white spins couple to black sites in at most one tile. The Gibbs weights factor over tiles under this conditioning and so does the matrix $\rho$. The conditional matrix for a tile depends only on incident marked spins, whose number is at most a constant times its perimeter. The same reasoning works inside a single tile with its incident separator spins fixed arbitrarily, or with missing neighbors at a free edge. Some of these fixed white spins may lie inside the geometric tile in the one-site boundary layer.

If $\rho_B$ are the unconditioned tile marginals in such a partition, concavity applied to the whole product mixture and the upper mixture bound applied to each tile give
\[
0\le \sum_B S(\rho_B)-S(\rho)\le
\sum_B \#\{\text{incident marked white spins at }B\}.
\]
For side $t$ the loss per black site is $O(1/t)$, plus a vanishing fraction near the boundary. Remainders can be partitioned into singletons. This estimate applies again inside a tile conditioned on any exterior assignment.

The only phase input is the Aizenman--Higuchi classification as summarized in \cite[abstract and \S1]{cv}. Every infinite-volume zero-field nearest-neighbor ferromagnetic square-lattice Gibbs law at finite $2K$ is a mixture of plus and minus, which agree in the uniqueness regime. For any \emph{fixed} even $t$, the law on a $t$-tile and its white neighbors deep inside any growing box becomes arbitrarily close to the set of such mixture marginals, uniformly in the boundary assignment. Otherwise recenter a violating sequence and take a diagonal subsequence of local laws. Every fixed interior specification holds eventually there, hence the limit is an infinite-volume Gibbs law, a contradiction. We only use translations preserving the coloring.

Global flip conjugates the two local matrices by a permutation. Therefore their mixture has entropy between the plus entropy and that entropy plus one bit. By fixed-dimensional continuity, a deep tile has entropy within $1+o(1)$ bits of its plus value. Apply the preceding perimeter estimate to a large square with arbitrary fixed adjacent whites, tiling it into fixed $t$-squares. The proportion of tiles at bounded distance from the boundary vanishes. First make the bulk approximation accurate at fixed $t$, then let $t$ increase. This proves \emph{uniform} convergence to $h(K)$ of the entropy per black site over all the large conditioned tiles described above. No uniform rate in $t$ is needed.

\subsection{Concentration of the spectral measure}

The entropy limit alone need not imply concentration. Now partition the full square into even squares of side $m\to\infty$ with $m=o(L)$, using singleton tiles for the leftover black sites. Marked white spins number $O(n/m+Lm)=o(n)$. There are at most $2^{o(n)}$ assignments. For every assignment the product matrix has entropy $nh(K)+o(n)$ uniformly by the preceding entropy estimate.

Sampling an eigenvalue with probability equal to that eigenvalue in the whole product matrix for one assignment makes its negative log the sum of independent tile surprises. For one tile on $b$ black sites, the probability of surprise exceeding $b+x$ is at most $2^{-x}$, by counting its at most $2^b$ eigenvalues. The second moment is $O((b+1)^2)$. Total variance is $O(nm^2)=o(n^2)$. Chebyshev thus gives uniform concentration per site at $h(K)$ for each whole product matrix.

For every fixed $\epsilon>0$, each conditional product matrix has mass $1-o(1)$ on a subspace of dimension at most $2^{n(h+\epsilon)}$. Their span, of dimension at most $2^{n(h+\epsilon)+o(n)}$, captures that much mass of the mixture. Conversely every rank at most $2^{n(h-2\epsilon)}$ projection has mass in each conditional product matrix at most $o(1)+2^{-\epsilon n}$, by separating out eigenvalues larger than $2^{-n(h-\epsilon)}$. Average over assignments. The projection onto mixture eigenvalues greater than $2^{-n(h-2\epsilon)}$ obeys this rank bound. In the other direction the leading eigenvalues of the mixture up to the span dimension capture at least as much mass as the span. Among them those smaller than $2^{-n(h+2\epsilon)}$ carry vanishing mass. This proves the required singular surprise concentration for $P$. Theorem~\ref{thm:profile} now gives the claimed width.

\subsection{Strict bounds and limiting behavior}

For $K=0$ the two strings are independent and $\rho$ is pure. For finite $K$, the off-diagonal entry of each one-site marginal is at least $1/(2\cosh(8K))$. Its entropy is at most the binary entropy of $1/2+1/(2\cosh(8K))$. Subadditivity gives $h<1$ and $h\to0$ as $K\downarrow0$.

For strict positivity take two independent white draws $w,w'$ from the doubled-coupling law. Then
$\operatorname{tr}\rho^2=\mathbb E\prod_x |\langle\phi_x(w),\phi_x(w')\rangle|^2$.
Choose a positive density of interior black sites with disjoint white neighborhoods. Each selected star has conditional probability at least $p_K>0$ of four plus neighbors in one draw and four minus in the other, even conditioning on all other white spins. This follows by the single-site conditional lower bound $(1+e^{16K})^{-1}$ and repeated conditioning. On this event the local squared overlap is $\cosh(8K)^{-2}<1$. Drop the unselected factors and successively integrate each disjoint star. The purity is at most $(1-p_K(1-\cosh(8K)^{-2}))^{c n}$. Jensen gives $S(\rho)\ge-\log_2\operatorname{tr}\rho^2$, so $h>0$.

Finally $S(\rho)$ is at most the entropy of its spin-basis diagonal, hence at most the full classical entropy at $2K$. Write $D$ for the number of disagreeing edges and $E$ for the edge count. In natural units the classical entropy equals $\log Z-2K E+4K\mathbb E D\ge4K\mathbb E D$ by the aligned configuration. It is at most $2n\log 2$, so $\mathbb E D/E=O(1/K)$. The initial spin and all edge disagreements determine the configuration. Classical subadditivity and binary entropy concavity bound the entropy in bits by $1+E h_2(\mathbb E D/E)$. Divide by $n$ and let $K\to\infty$ to conclude. \hfill$\square$

Figure~\ref{fig:entropy} gives the entropy densities for two finite squares, computed by summing over all configurations.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small]
\begin{scope}[x=.76cm,y=.76cm]
\foreach \i in {0,...,3}{
  \draw (0,\i)--(3,\i) (\i,0)--(\i,3);
}
\foreach \i in {0,...,3}{
  \foreach \j in {0,...,3}{
    \pgfmathtruncatemacro{\colorindex}{mod(\i+\j,2)}
    \ifnum\colorindex=0
      \fill (\i,\j) circle(3pt);
    \else
      \draw[fill=white] (\i,\j) circle(3pt);
    \fi
  }
}
\end{scope}
\begin{axis}[
  at={(5.1cm,-.42cm)},anchor=south west,
  scale only axis,width=7.3cm,height=3.25cm,
  xmin=0,xmax=1.2,ymin=0,ymax=.60,
  axis lines=left,axis line style={-},tick align=outside,
  xtick={0,.2,.4,.6,.8,1,1.2},ytick={0,.2,.4,.6},
  xlabel={$K$},ylabel={$S(\rho)/n$},
  tick label style={font=\footnotesize},clip=false]
\addplot[black,thick,no marks] table[x=K,y=htwo]{round2/entropy.tex};
\addplot[black,thick,dashed,no marks] table[x=K,y=hfour]{round2/entropy.tex};
\node[below] at (axis cs:.94,.49) {$L=2$};
\node[above] at (axis cs:.94,.14) {$L=4$};
\end{axis}
\end{tikzpicture}
\caption{The two sublattices for $L=4$ (left) and the entropy in bits per black site for free squares of side $L=2,4$ (right). At fixed $L$ the two aligned configurations contribute one bit in the limit $K\to\infty$, giving the respective limits $1/2$ and $1/8$. The finite curves do not locate a thermodynamic singularity.}
\label{fig:entropy}
\end{figure}

\clearpage
\disclosure


\begin{thebibliography}{10}\small
\bibitem{feng} Pengbin Feng. \emph{Arithmetic Tensor Geometry and the Cost of Sharing Information}. \arxiv{2612.21913v1}, 2026.
\bibitem{geo} OpenAI. \openpre{Euclidean-geometry-in-the-asymptotic-spectrum-of-tensors-November-24-2026}{\emph{Euclidean geometry in the asymptotic spectrum of tensors}}. OpenAI Math Release, 24 November 2026.
\bibitem{atg} OpenAI. \openpre{Arithmetic-tensor-geometry-December-11-2026}{\emph{Arithmetic tensor geometry}}. OpenAI Math Release, 11 December 2026.

\bibitem{prior} Yan Ru Pei. \href{https://peabrane.github.io/files/pei-2026-crossing-cancellation.pdf}{\emph{The cost of cancellation in tensor crossings}}. Working paper, 2026.
\bibitem{cv} Loren Coquille and Yvan Velenik. A finite-volume version of Aizenman--Higuchi theorem for the 2d Ising model. \emph{Probability Theory and Related Fields} 153 (2012), 25--44. \arxiv{1003.6034v3}.
\bibitem{bks} Igor Bjelakovi\'c, Tyll Kr\"uger, Rainer Siegmund-Schultze and Arleta Szko\l a. The Shannon--McMillan theorem for ergodic quantum lattice systems. \arxiv{math/0207121v3}.
\bibitem{df} Souvik Dutta and Thomas Faulkner. A canonical purification for the entanglement wedge cross-section. \arxiv{1905.00577}.
\bibitem{peps} F. Verstraete, M. M. Wolf, D. P\'erez-Garc\'ia and J. I. Cirac. Criticality, the area law, and the computational power of PEPS. \arxiv{quant-ph/0601075}.
\bibitem{sl} Y. Chen, Z. D. Wang and F. C. Zhang. Exploring quantum phase transitions with a novel sublattice entanglement scenario. \arxiv{quant-ph/0512143}.
\end{thebibliography}
\end{document}